\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Sun's series of type VIII and a modular form of level 30},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Zm}{Z_{30}}
\newcommand{\fD}{\mathfrak D}
\newcommand{\Sy}{\operatorname{Sym}^2}
\newcommand{\sy}{\mathfrak s}
\newcommand{\ord}{\operatorname{ord}}
\allowdisplaybreaks[1]
\title[Sun's series of type VIII and level 30]{Sun's series of type VIII and a modular form of level 30}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\subjclass[2020]{Primary 11Y60; Secondary 11F11, 33C45, 34M03, 11B65}
\keywords{Series for $1/\pi$, generalized central trinomial coefficients, modular forms of level 30, zero estimates, conjectures of Z.-W.~Sun}
\begin{document}
\begin{abstract}
Four of the series for $1/\pi$ conjectured by Z.-W.~Sun have summands of the form $T_n(b_1,c_1)T_n(b_2,c_2)^2/m^n$, where $T_n(b,c)$ is a generalized central trinomial coefficient, and each of them has a companion with a weight of degree five. It is shown that the four series lie on one line of the space of parameters, and that on this line the generating function is, up to an explicit algebraic factor, the modular form of weight two and level $30$ of Campbell, Cooper and Ye, expanded in its Hauptmodul; the first moment in $n$ is a combination of the generating function and its derivative. The proof uses a linear differential system of rank $18$ obtained from the recurrences of the summands, and a zero estimate that turns the vanishing of finitely many Taylor coefficients into an identity. Two consequences follow. Each companion is an explicit rational multiple of its series, without any modular input. With the singular values of Campbell, Cooper and Ye, the four series of Sun, three further series with rational parameters, and the four companions are evaluated; the seven series correspond to the seven rational entries of the table of level $30$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For numbers $b$ and $c$ the generalized central trinomial coefficient $T_n(b,c)$ is the coefficient of $X^n$ in $(X^2+bX+c)^n$; one puts $T_{-1}(b,c)=0$. Sun \cite[Conjecture~3.6]{Sun20} found four series for $1/\pi$ of the shape
\begin{equation}\label{eq:shape}
\sum_{n=0}^{\infty}(A+Bn)\,\frac{T_n(b_1,c_1)\,T_n(b_2,c_2)^2}{m^n}=\frac{C}{\pi},
\end{equation}
which are labelled (VIII1)--(VIII4) in \cite{Sun21}, and later a companion of each of them, in which the weight $A+Bn$ is replaced by $n^3$ times a quadratic polynomial \cite[Conjecture~7.8]{Sun21}. The subject of the following pages is the structure behind these eight series.

\subsection{The theorems}\label{ss:results}
Let
\begin{equation}\label{eq:line}
A_n(w)=T_n(1-3w,w^2),\qquad B_n(w)=T_n(1,w),\qquad r(w)=\frac{w}{(1-w)(1-4w)^2},
\end{equation}
and define, as power series in $w$,
\begin{equation}\label{eq:FJ}
F(w)=\sum_{n=0}^{\infty}r(w)^nA_n(w)B_n(w)^2,\qquad J(w)=\sum_{n=0}^{\infty}n\,r(w)^nA_n(w)B_n(w)^2 .
\end{equation}
By the homogeneity $T_n(\lambda b,\lambda^2c)=\lambda^nT_n(b,c)$, with $t=1/w$,
\begin{equation}\label{eq:homog}
r(w)^nA_n(w)B_n(w)^2=\frac{T_n(t-3,1)\,T_n(t,t)^2}{\bigl(t(t-1)(t-4)^2\bigr)^n},
\end{equation}
and the summands of (VIII1)--(VIII4) are obtained for $t=-1,10,-5,-11$, because $T_n(-b,c)=(-1)^nT_n(b,c)$; for instance, $t=10$ gives $T_n(7,1)T_n(10,10)^2/3240^n$. The function $J$ is not $w\,\dd F/\dd w$, since the trinomial coefficients depend on $w$.

On the modular side let
\begin{equation}\label{eq:GH}
G(X)=(1+5X)(1+4X)(1+X)(1-4X),\qquad H(X)=-4X(1-4X-58X^2-75X^3),
\end{equation}
let $\theta_X=X\,\dd/\dd X$, and let $\Zm(X)=\sum_{n\ge0}T(n)X^n$ be the power series with $T(0)=1$ that is annihilated by
\begin{equation}\label{eq:LZ}
L_Z=G\,\theta_X^3+\tfrac32(\theta_XG)\,\theta_X^2+\bigl(\tfrac12\theta_X^2G-H\bigr)\theta_X-\tfrac12\theta_XH .
\end{equation}
The indicial polynomial of $L_Z$ at $X=0$ is $s^3$, so that $\Zm$ exists and is unique; its first terms are $\Zm=1-2X+8X^2-24X^3+100X^4-\cdots$. By \cite[Theorems~2.1 and~2.2, Tables~2--4]{CCY}, $\Zm(X)$ is the expansion of the modular form
\[
\Bigl(\frac{\eta_1\eta_2\eta_3\eta_5\eta_6\eta_{10}\eta_{15}\eta_{30}}{X_{30}^3}\Bigr)^{1/2},\qquad\eta_k=\eta(k\tau),
\]
of weight two for $\Gamma_0(30)+$ in powers of the Hauptmodul $X_{30}$ given by $1/X_{30}=v+1/v-2$, $v=\eta_1\eta_2\eta_{15}\eta_{30}/(\eta_3\eta_5\eta_6\eta_{10})$.

\begin{mainthm}[Parametrisation of level $30$]\label{t:A}
The following identities hold between power series in $w$:
\begin{equation}\label{eq:A1}
F(w)=\rho(w)\,\Zm\Bigl(\frac{w}{1-5w}\Bigr),\qquad\rho(w)=\frac{(1-4w)\sqrt{1-w}}{(1-5w)^{3/2}},
\end{equation}
\begin{multline}\label{eq:A2}
15(w-1)(3w-1)(w^2-6w+1)\,J(w)=-w(21w^3-53w^2+53w-9)\,F(w)\\
+2(w-1)(4w-1)(21w^2-20w+3)\,w\frac{\dd F}{\dd w}(w) .
\end{multline}
The series \eqref{eq:FJ} converge for every real $w$ with $-1\le w\le\frac1{10}$ and define analytic functions in a neighbourhood of this segment; there \eqref{eq:A2} holds, and \eqref{eq:A1} holds with the analytic continuation of $\Zm$ along the segment $[-\frac16,\frac15]$.
\end{mainthm}

Theorem~\ref{t:A} does not use the theory of modular forms: $\Zm$ enters through the operator \eqref{eq:LZ} only. The second theorem is also independent of modular forms. For $1\le j\le4$ let $a_{j,n}$ be the summand of the $j$-th series of Sun,
\begin{gather*}
a_{1,n}=\frac{T_n(4,1)T_n(1,-1)^2}{(-50)^n},\qquad a_{2,n}=\frac{T_n(7,1)T_n(10,10)^2}{3240^n},\\
a_{3,n}=\frac{T_n(8,1)T_n(5,-5)^2}{(-2430)^n},\qquad a_{4,n}=\frac{T_n(14,1)T_n(11,-11)^2}{(-29700)^n},
\end{gather*}
and let $V_j(n)$ be its linear weight: $V_1=40n+13$, $V_2=1435n+113$, $V_3=840n+197$, $V_4=39480n+7321$.

\begin{mainthm}[The companions are multiples of the series]\label{t:B}
Let
\begin{align*}
Q_1(n)&=4158282880\,n^2-22813966696\,n+40778481375,\\
Q_2(n)&=498872838526220266559278065\,n^2-7594176317285717732725105481\,n\\
&\qquad+15117694789961557184766131894,\\
Q_3(n)&=1921491176698673825280\,n^2-2877654926621770908536\,n\\
&\qquad+2447787507626240957299,\\
Q_4(n)&=46821333085900052992621725937920\,n^2\\
&\;\;-71580243731698230860035196766952\,n+47098473251985583734378482612735,
\end{align*}
and
\begin{gather*}
\lambda_1=-\frac{5846211125593}{152064},\qquad\lambda_2=-\frac{216904068529115183869364828}{847},\\
\lambda_3=\frac{152394001132597007907}{25088},\qquad\lambda_4=\frac{5285019215315877018537815162857}{541184} .
\end{gather*}
Then, for $j=1,2,3,4$, the following identity between absolutely convergent series holds:
\begin{equation}\label{eq:B}
\sum_{n=1}^{\infty}n^3\,Q_j(n)\,a_{j,n}=\lambda_j\sum_{n=0}^{\infty}V_j(n)\,a_{j,n} .
\end{equation}
\end{mainthm}

The third theorem uses the evaluations of \cite{CCY} at seven points.

\begin{mainthm}[Evaluations]\label{t:C}
One has
\begin{align}
\sum_{n=0}^{\infty}(40n+13)\,\frac{T_n(4,1)T_n(1,-1)^2}{(-50)^n}&=\frac{55\sqrt{15}}{9\pi},\label{eq:VIII1}\\
\sum_{n=0}^{\infty}(1435n+113)\,\frac{T_n(7,1)T_n(10,10)^2}{3240^n}&=\frac{1452\sqrt5}{\pi},\label{eq:VIII2}\\
\sum_{n=0}^{\infty}(840n+197)\,\frac{T_n(8,1)T_n(5,-5)^2}{(-2430)^n}&=\frac{189\sqrt{15}}{2\pi},\label{eq:VIII3}\\
\sum_{n=0}^{\infty}(39480n+7321)\,\frac{T_n(14,1)T_n(11,-11)^2}{(-29700)^n}&=\frac{6795\sqrt5}{\pi},\label{eq:VIII4}\\
\sum_{n=0}^{\infty}(44880n+4189)\,\frac{T_n(22,1)T_n(25,25)^2}{264600^n}&=\frac{15705\sqrt2}{\pi},\label{eq:C1}\\
\sum_{n=0}^{\infty}(31999440n+2789843)\,\frac{T_n(46,1)T_n(49,49)^2}{4762800^n}&=\frac{2950290\sqrt{15}}{\pi},\label{eq:C2}\\
\sum_{n=0}^{\infty}(158424n+18611)\,\frac{T_n(48,1)T_n(45,-45)^2}{(-4970070)^n}&=\frac{199969\sqrt{23}}{20\pi}.\label{eq:C3}
\end{align}
Consequently, with the notation of Theorem~\ref{t:B},
\begin{equation}\label{eq:VIIIS}
\begin{aligned}
\sum_{n=1}^{\infty}n^3Q_1(n)\,a_{1,n}&=-\frac{29231055627965\sqrt{15}}{124416\,\pi},\\
\sum_{n=1}^{\infty}n^3Q_2(n)\,a_{2,n}&=-\frac{2602848822349382206432377936\sqrt5}{7\,\pi},\\
\sum_{n=1}^{\infty}n^3Q_3(n)\,a_{3,n}&=\frac{4114638030580119213489\sqrt{15}}{7168\,\pi},\\
\sum_{n=1}^{\infty}n^3Q_4(n)\,a_{4,n}&=\frac{237825864689214465834201682328565\sqrt5}{3584\,\pi}.
\end{aligned}
\end{equation}
\end{mainthm}

The identities \eqref{eq:VIII1}--\eqref{eq:VIII4} are (VIII1)--(VIII4), and \eqref{eq:VIIIS} contains the four companions (VIII1S)--(VIII4S) with the constants of \cite[Conjecture~7.8]{Sun21}. In \eqref{eq:C1} and \eqref{eq:C2} one may write $T_n(25,25)^2/264600^n=T_n(5,1)^2/10584^n$ and $T_n(49,49)^2/4762800^n=T_n(7,1)^2/97200^n$, and in \eqref{eq:C3} $T_n(45,-45)^2/(-4970070)^n=T_n(15,-5)^2/(-552230)^n$.

\subsection{Earlier work}\label{ss:earlier}
The results are compared with the following ones.

\smallskip\noindent\emph{The conjectures.} The four series were stated by Sun in \cite[Conjecture~3.6]{Sun20} and the companions in \cite[Conjecture~7.8]{Sun21}. Series with $\binom{2n}{n}^2T_n(b,c)$, with $\binom{2n}{n}T_n(b,c)^2$ and with other products were proved by means of generating functions of Legendre polynomials and modular parametrisations \cite{CWZ13,Zud14}; for the product of a trinomial coefficient with the square of another one the authors are not aware of an earlier tool of this kind.

\smallskip\noindent\emph{The modular side.} Campbell, Cooper and Ye \cite{CCY} classify the series for $1/\pi$ attached to the genus-zero groups $\Gamma_0(\ell)+$. For each level they give the Hauptmodul, the modular form of weight two, the polynomials $G$ and $H$, and tables of singular values; the general evaluation \cite[Theorem~2.4]{CCY} is the theorem of Chan, Chan and Liu \cite{CCL}. For $\ell=30$ the table \cite[Table~39]{CCY} has seven rows in which the value of the Hauptmodul is rational, and \cite[Example~6.3]{CCY} treats the row that lies on the circle of convergence. Trinomial coefficients do not occur in \cite{CCY}.

\smallskip\noindent\emph{Proofs by real integrals.} The public repository \cite{Atlas} is a collection of series for $1/\pi$ with notes written in Chinese; it does not name an author, and its notes were added between 20 and 23 December 2026. According to these notes, (VIII1) and (VIII2) (\texttt{sun\_mixed\_45\_zh.md}) and (VIII3) and (VIII4) (\texttt{sun\_viii34\_square\_zh.md}) are derived there from explicit vector fields on a double integral, without modular forms, and a further note (\texttt{sun\_viii\_five\_zh.md}) finds five more series by a search with the same method, three of which are \eqref{eq:C1}, \eqref{eq:C2} and \eqref{eq:C3}. The note \texttt{sun\_primed\_S\_zh.md} states the four companions; it describes their derivation as an expansion of the weight of degree five on the curves of the linear series, followed by linear elimination. We have read the last note in full; of the other three we know the statements and the outline of the method.

\smallskip\noindent\emph{What is done here.} Theorem~\ref{t:A} identifies the family \eqref{eq:line} with the modular family of level $30$ of \cite{CCY}; as far as the authors know this identification is new. It explains the eleven evaluations at once: the seven series \eqref{eq:VIII1}--\eqref{eq:C3} are the images of the seven rational rows of \cite[Table~39]{CCY}, and their weights are computed from the entries of that table by a rational formula (Remark~\ref{r:reconstruct}). Theorem~\ref{t:B} shows that each companion is tied to its series by an identity that holds for the coefficients themselves. Theorem~\ref{t:C} is a second derivation of the evaluations, independent of the one in \cite{Atlas}; it rests on \cite{CCY}. The zero estimate of Section~\ref{s:zero} is a general statement about regular singular systems with nilpotent residue and may be useful for other identifications of this kind.

\subsection{Method of proof}\label{ss:method}
The coefficients $A_n$ and $B_n$ satisfy three-term recurrences in $n$ and first-order differential equations in $w$ that involve $A_{n-1}$ and $B_{n-1}$. The six products $r^nA_{n-a}B_{n-b}B_{n-c}$ with $a,b,c\in\{0,1\}$ therefore form a vector $v_n$ with $w\,\dd v_n/\dd w=(L_0+nL_1)v_n$ and $(n+1)^3v_{n+1}=rR(n)v_n$, where $R(n)$ is a cubic polynomial in $n$. Summation over $n$ gives a closed differential system of rank $18$ for the moments $\sum_nn^kv_n$, $k=0,1,2$, with polynomial coefficients of degree at most $10$ and nilpotent residue at $w=0$ (Section~\ref{s:system}). The two statements of Theorem~\ref{t:A} say that two explicit rows $\ell$ with polynomial entries annihilate the solution $Y$ of this system. A zero estimate (Lemma~\ref{l:zero}) bounds the order of vanishing of $\ell Y$ at $w=0$, if $\ell Y\ne0$, by $1692$ and $1602$ in the two cases; the first $2161$ Taylor coefficients of $\ell Y$ are computed exactly and vanish (Section~\ref{s:ident}). Section~\ref{s:conv} proves the convergence on $[-1,\frac1{10}]$. The moments of orders $3,4,5$ are linear in $Y$; at each of the four points of Sun the two rows and their derivatives give six linear relations, and modulo these the row of the weight of degree five is proportional to the row of the linear weight (Section~\ref{s:comp}). Finally \eqref{eq:A1} and \eqref{eq:A2} express $\sum(A+Bn)r^nA_nB_n^2$ through $\Zm$ and $\theta_X\Zm$ at $X=w/(1-5w)$, and the values of \cite{CCY} are inserted (Section~\ref{s:eval}). Figure~\ref{fig:dep} shows the dependencies.

\begin{figure}[ht]
\centering
\includegraphics[width=0.96\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the results. Shaded boxes are results taken from other sources, dashed boxes contain the steps verified by computation (Section~\ref{s:code}), and thick boxes are the main theorems.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:org}
Sections~\ref{s:system}--\ref{s:conv} prove Theorem~\ref{t:A}, Section~\ref{s:comp} proves Theorem~\ref{t:B}, Section~\ref{s:eval} proves Theorem~\ref{t:C}, Section~\ref{s:remarks} contains remarks and Section~\ref{s:code} describes the programs. Throughout, $\theta=w\,\dd/\dd w$, vectors are columns unless they are called rows, $e_i$ is the $i$-th unit row of length $18$, and $I_k$ is the unit matrix of size $k$. Square roots of positive numbers are positive, and $\rho(0)=1$.

\section{A differential system of rank eighteen}\label{s:system}
This section derives the differential system from the recurrences of the trinomial coefficients.

\subsection{Recurrences and derivatives}\label{ss:rec}
The following properties of the coefficients $T_n=T_n(b,c)$ are classical; the proofs are included for completeness. Throughout, $\Delta=1-2bv+(b^2-4c)v^2$, a polynomial in a variable $v$.

\begin{lemma}\label{l:T}
Let $b$ and $c$ be complex numbers and let $\sqrt c$ be either square root of $c$.
\begin{enumerate}
\item[\textup{(i)}] One has
\[
T_n(b,c)=\sum_{k=0}^{\lfloor n/2\rfloor}\binom n{2k}\binom{2k}k\,b^{n-2k}c^k=\frac1\pi\int_0^\pi\bigl(b+2\sqrt c\cos s\bigr)^n\dd s ,
\]
and $|T_n(b,c)|\le\mu(b,c)^n$ with $\mu(b,c)=\max_{0\le s\le\pi}\bigl|b+2\sqrt c\cos s\bigr|$. The number $\mu(b,c)$ does not depend on the choice of the square root, and $\mu$ is a continuous function on $\mathbb C^2$.
\item[\textup{(ii)}] $\sum_{n\ge0}T_n(b,c)\,v^n=\Delta^{-1/2}$ as power series in $v$.
\item[\textup{(iii)}] For $n\ge0$,
\begin{equation}\label{eq:rec}
(n+1)T_{n+1}=(2n+1)\,b\,T_n-n\,(b^2-4c)\,T_{n-1} .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(i) In the expansion of $(X^2+bX+c)^n$ the monomial $X^n$ arises by taking $X^2$ from $k$ of the factors, $c$ from $k$ other factors and $bX$ from the remaining $n-2k$ factors; there are $n!/(k!\,k!\,(n-2k)!)=\binom n{2k}\binom{2k}k$ such choices. This is the first formula. For the second one expand $(b+2\sqrt c\cos s)^n=\sum_j\binom njb^{n-j}(2\sqrt c)^j\cos^js$. The substitution $s\mapsto\pi-s$ gives $\int_0^\pi\cos^js\,\dd s=0$ for odd $j$, and $\frac1\pi\int_0^\pi\cos^{2k}s\,\dd s=4^{-k}\binom{2k}k$; hence the integral is $\sum_k\binom n{2k}b^{n-2k}(4c)^k\,4^{-k}\binom{2k}k$. The bound follows from the integral. The same substitution replaces $\sqrt c$ by $-\sqrt c$ in the maximum, so that $\mu$ does not depend on the square root. The function $(b,\sigma)\mapsto\max_{0\le s\le\pi}|b+2\sigma\cos s|$ is continuous on $\mathbb C^2$, as a maximum over a compact interval of a jointly continuous function, and it is even in $\sigma$; hence it is a continuous function of $(b,\sigma^2)$.

(ii) By (i), and by the expansions $\sum_{m\ge0}\binom{m+2k}{2k}x^m=(1-x)^{-2k-1}$ and $\sum_{k\ge0}\binom{2k}ky^k=(1-4y)^{-1/2}$,
\begin{align*}
\sum_{n\ge0}T_nv^n&=\sum_{k\ge0}\binom{2k}k(cv^2)^k\sum_{m\ge0}\binom{m+2k}{2k}(bv)^m=\sum_{k\ge0}\binom{2k}k\frac{(cv^2)^k}{(1-bv)^{2k+1}}\\
&=\frac1{1-bv}\Bigl(1-\frac{4cv^2}{(1-bv)^2}\Bigr)^{-1/2}=\bigl((1-bv)^2-4cv^2\bigr)^{-1/2}=\Delta^{-1/2}.
\end{align*}

(iii) Since $\frac{\dd}{\dd v}\Delta^{-1/2}=-\frac12\Delta'\Delta^{-3/2}$ and $-\frac12\Delta'=b-(b^2-4c)v$, part (ii) gives $\Delta\sum_nnT_nv^{n-1}=\bigl(b-(b^2-4c)v\bigr)\sum_nT_nv^n$. The coefficient of $v^n$ is
\[
(n+1)T_{n+1}-2bn\,T_n+(b^2-4c)(n-1)T_{n-1}=b\,T_n-(b^2-4c)\,T_{n-1},
\]
which is \eqref{eq:rec}.
\end{proof}

\begin{lemma}\label{l:deriv}
For $n\ge0$ one has $\partial T_n/\partial b=nT_{n-1}$ and $2c\,\partial T_n/\partial c=n(T_n-bT_{n-1})$. Consequently, if $b$ and $c\ne0$ are rational functions of $w$, then
\begin{equation}\label{eq:thT}
\theta T_n=n\Bigl(\frac{\theta c}{2c}\,T_n+\Bigl(\theta b-\frac{b\,\theta c}{2c}\Bigr)T_{n-1}\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
Differentiating the generating function of Lemma~\ref{l:T}(ii) with respect to $c$ and to $v$, with $\partial\Delta/\partial c=-4v^2$ and $v\,\partial\Delta/\partial v=-2bv+2(b^2-4c)v^2$, gives $\sum_n(\partial T_n/\partial c)v^n=2v^2\Delta^{-3/2}$ and $\sum_nnT_nv^n=(bv-(b^2-4c)v^2)\Delta^{-3/2}$, hence
\[
\sum_{n}nbT_{n-1}v^n=bv\Bigl(v\frac{\dd}{\dd v}+1\Bigr)\Delta^{-1/2}=bv\bigl(bv-(b^2-4c)v^2+\Delta\bigr)\Delta^{-3/2}=bv(1-bv)\Delta^{-3/2}
\]
and $\sum_nn(T_n-bT_{n-1})v^n=4cv^2\Delta^{-3/2}$, which is the second formula. The homogeneity $T_n(\lambda b,\lambda^2c)=\lambda^nT_n(b,c)$ gives $b\,\partial T_n/\partial b+2c\,\partial T_n/\partial c=nT_n$, and the first formula follows. Formula \eqref{eq:thT} is the chain rule.
\end{proof}

For the two families of \eqref{eq:line} one has $(b,c)=(1-3w,w^2)$ and $(b,c)=(1,w)$, hence $b^2-4c=d_A$ and $b^2-4c=d_B$ with
\[
d_A=(1-w)(1-5w),\qquad d_B=1-4w,
\]
In the first family $\theta c/(2c)=1$ and $\theta b-b\,\theta c/(2c)=-3w-(1-3w)=-1$; in the second one $\theta c/(2c)=\frac12$ and $\theta b-b\,\theta c/(2c)=-\frac12$. Thus \eqref{eq:thT} becomes
\begin{equation}\label{eq:thAB}
\theta A_n=n(A_n-A_{n-1}),\qquad\theta B_n=\tfrac n2(B_n-B_{n-1}).
\end{equation}
Put
\begin{gather*}
L_A(n)=\begin{pmatrix}n&-n\\[2pt] \dfrac{n}{d_A}&n-1-\dfrac{(2n-1)(1-3w)}{d_A}\end{pmatrix},\qquad
L_B(n)=\begin{pmatrix}\dfrac n2&-\dfrac n2\\[6pt] \dfrac{n}{2d_B}&\dfrac{n-1}2-\dfrac{2n-1}{2d_B}\end{pmatrix},\\
C_A(n)=\begin{pmatrix}(2n+1)(1-3w)&-n\,d_A\\ n+1&0\end{pmatrix},\qquad
C_B(n)=\begin{pmatrix}2n+1&-n\,d_B\\ n+1&0\end{pmatrix}.
\end{gather*}

\begin{lemma}\label{l:pairs}
For $n\ge0$, with $A_{-1}=B_{-1}=0$,
\[
\theta\begin{pmatrix}A_n\\A_{n-1}\end{pmatrix}=L_A(n)\begin{pmatrix}A_n\\A_{n-1}\end{pmatrix},\qquad(n+1)\begin{pmatrix}A_{n+1}\\A_n\end{pmatrix}=C_A(n)\begin{pmatrix}A_n\\A_{n-1}\end{pmatrix},
\]
and the same holds for $B$ with $L_B(n)$ and $C_B(n)$.
\end{lemma}

\begin{proof}
The first rows of the statements with $C_A$ and $C_B$ are the recurrence \eqref{eq:rec}, in which $b=1-3w$, $b^2-4c=d_A$, respectively $b=1$, $b^2-4c=d_B$; the second rows are the identities $(n+1)A_n=(n+1)A_n$ and $(n+1)B_n=(n+1)B_n$. The first rows of the statements with $L_A$ and $L_B$ are \eqref{eq:thAB}. For the second rows let $n\ge1$. By \eqref{eq:thAB}, $\theta A_{n-1}=(n-1)(A_{n-1}-A_{n-2})$, and \eqref{eq:rec} with $n-1$ in place of $n$ gives $(n-1)A_{n-2}=\bigl((2n-1)(1-3w)A_{n-1}-nA_n\bigr)/d_A$; hence
\[
\theta A_{n-1}=\frac n{d_A}\,A_n+\Bigl(n-1-\frac{(2n-1)(1-3w)}{d_A}\Bigr)A_{n-1},
\]
which is the second row of $L_A(n)$. For the second family, \eqref{eq:thAB} gives $\theta B_{n-1}=\frac{n-1}2(B_{n-1}-B_{n-2})$ and \eqref{eq:rec} gives $(n-1)B_{n-2}=\bigl((2n-1)B_{n-1}-nB_n\bigr)/d_B$; hence
\[
\theta B_{n-1}=\frac n{2d_B}\,B_n+\Bigl(\frac{n-1}2-\frac{2n-1}{2d_B}\Bigr)B_{n-1},
\]
which is the second row of $L_B(n)$. For $n=0$ the pairs are $(1,0)$ and the first columns of $L_A(0)$ and $L_B(0)$ vanish.
\end{proof}

\subsection{The vectors and their moments}\label{ss:moments}
For a matrix $C=\bigl(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\bigr)$ let
\[
\Sy C=\begin{pmatrix}a^2&2ab&b^2\\ac&ad+bc&bd\\c^2&2cd&d^2\end{pmatrix},\qquad\sy(C)=\begin{pmatrix}2a&2b&0\\c&a+d&b\\0&2c&2d\end{pmatrix}.
\]
If a pair $(x,y)$ is transformed by $C$, then $(x^2,xy,y^2)$ is transformed by $\Sy C$: for $x'=ax+by$ and $y'=cx+dy$,
\begin{gather*}
x'^2=a^2x^2+2ab\,xy+b^2y^2,\qquad y'^2=c^2x^2+2cd\,xy+d^2y^2,\\
x'y'=ac\,x^2+(ad+bc)\,xy+bd\,y^2 .
\end{gather*}
In particular $\Sy(\lambda C)=\lambda^2\,\Sy C$ for a scalar $\lambda$. If a derivation $\theta$ acts on $(x,y)$ by $C$, that is, $\theta x=ax+by$ and $\theta y=cx+dy$, then it acts on $(x^2,xy,y^2)$ by $\sy(C)$:
\[
\theta(x^2)=2a\,x^2+2b\,xy,\qquad\theta(xy)=c\,x^2+(a+d)\,xy+b\,y^2,\qquad\theta(y^2)=2c\,xy+2d\,y^2 .
\]
Define
\begin{equation}\label{eq:vn}
v_n=r^n\begin{pmatrix}A_n\\A_{n-1}\end{pmatrix}\otimes\begin{pmatrix}B_n^2\\B_nB_{n-1}\\B_{n-1}^2\end{pmatrix}\in\Q(w)^6\qquad(n\ge0);
\end{equation}
its first entry is $r^nA_nB_n^2$.

\begin{lemma}\label{l:vn}
There are matrices $L_0,L_1,R_0,R_1,R_2,R_3$ of size $6$ with entries in $\Q(w)$ such that, for all $n\ge0$,
\begin{equation}\label{eq:termwise}
\theta v_n=(L_0+nL_1)\,v_n,\qquad(n+1)^3v_{n+1}=r\,\bigl(R_0+nR_1+n^2R_2+n^3R_3\bigr)v_n .
\end{equation}
They are determined by the identities of polynomials in $n$
\[
L_0+nL_1=n\,\frac{\theta r}{r}\,I_6+L_A(n)\otimes I_3+I_2\otimes\sy\bigl(L_B(n)\bigr),\qquad\sum_{j=0}^3n^jR_j=C_A(n)\otimes\Sy C_B(n).
\]
\end{lemma}

\begin{proof}
Write $a_n=(A_n,A_{n-1})$ and $\beta_n=(B_n^2,B_nB_{n-1},B_{n-1}^2)$, as columns, so that $v_n=r^na_n\otimes\beta_n$. By Lemma~\ref{l:pairs} and the second property above, $\theta a_n=L_A(n)a_n$ and $\theta\beta_n=\sy(L_B(n))\beta_n$. The product rule and $\theta(r^n)=n(\theta r/r)\,r^n$ give
\begin{align*}
\theta v_n&=n\frac{\theta r}r\,v_n+r^n\bigl(L_A(n)a_n\bigr)\otimes\beta_n+r^na_n\otimes\bigl(\sy(L_B(n))\beta_n\bigr)\\
&=\Bigl(n\frac{\theta r}r\,I_6+L_A(n)\otimes I_3+I_2\otimes\sy(L_B(n))\Bigr)v_n .
\end{align*}
The entries of $L_A(n)$ and $L_B(n)$ are polynomials of degree at most one in $n$, and so are those of $\sy(L_B(n))$; this defines $L_0$ and $L_1$. By Lemma~\ref{l:pairs}, $(n+1)a_{n+1}=C_A(n)a_n$, and by the first property above, applied to the pair $(n+1)(B_{n+1},B_n)=C_B(n)(B_n,B_{n-1})$, one has $(n+1)^2\beta_{n+1}=\Sy C_B(n)\,\beta_n$. Hence
\[
(n+1)^3v_{n+1}=r^{n+1}\bigl((n+1)a_{n+1}\bigr)\otimes\bigl((n+1)^2\beta_{n+1}\bigr)=r\,\bigl(C_A(n)\otimes\Sy C_B(n)\bigr)v_n .
\]
The entries of $C_A(n)$ have degree at most one in $n$ and those of $\Sy C_B(n)$ degree at most two, so that the entries of the product have degree at most three; this defines $R_0,\dots,R_3$.
\end{proof}

Since $r\in w\,\Q[[w]]$ and $A_n,B_n\in\Q[w]$, the entries of $v_n$ are power series divisible by $w^n$, and the moments
\[
Y_k=\sum_{n=0}^{\infty}n^kv_n\in\Q[[w]]^6\qquad(k\ge0)
\]
are well defined. Thus $F$ is the first entry of $Y_0$ and $J$ is the first entry of $Y_1$.

\begin{proposition}\label{p:system}
The vector $Y=(Y_0,Y_1,Y_2)\in\Q[[w]]^{18}$ satisfies
\begin{equation}\label{eq:system}
d(w)\,\theta Y=P(w)\,Y,\qquad Y(0)=(1,0,\dots,0),
\end{equation}
where
\begin{equation}\label{eq:d}
d(w)=2(w-1)^2(3w-1)(4w-1)^2(5w-1)(9w-1)(w^2-6w+1)
\end{equation}
and $P=dM$ with
\begin{equation}\label{eq:M}
M=\begin{pmatrix}L_0&L_1&0\\0&L_0&L_1\\L_1\Xi_0&L_1\Xi_1&L_0+L_1\Xi_2\end{pmatrix},\qquad\Xi_j=(I_6-rR_3)^{-1}rR_j .
\end{equation}
The matrix $P$ has entries in $\Z[w]$ of degree at most $10$, and $P(0)^3=0$; moreover $d(0)=-2$ and $\deg d=9$.
\end{proposition}

\begin{proof}
Summing the first identity of \eqref{eq:termwise} multiplied by $n^k$ gives $\theta Y_k=L_0Y_k+L_1Y_{k+1}$. Summing the second one gives $Y_3=\sum_{n\ge0}(n+1)^3v_{n+1}=r(R_0Y_0+R_1Y_1+R_2Y_2+R_3Y_3)$. The matrix $I_6-rR_3$ is invertible over $\Q[[w]]$ because $r(0)=0$ and $R_3$ has polynomial entries, so that $Y_3=\Xi_0Y_0+\Xi_1Y_1+\Xi_2Y_2$ and $\theta Y=MY$. The initial value is $v_0(0)=(1,0)\otimes(1,0,0)$, and $Y_1(0)=Y_2(0)=0$. The matrices $L_0$, $L_1$, $R_0,\dots,R_3$, and with them $M$, are given by the explicit formulas above; the statements about $P=dM$ are verified by computing this matrix of rational functions in exact arithmetic (Section~\ref{s:code}). The denominators come from $d_A$, $d_B$, $r$ and from the determinant
\begin{equation}\label{eq:det}
\det(I_6-rR_3)=\frac{(3w-1)^2(5w-1)(9w-1)(w^2-6w+1)^2}{(w-1)^2(4w-1)^6} .
\end{equation}
\end{proof}

The number $18$ is the number of entries that are kept; no statement about the minimality of the system is needed.

\section{A zero estimate}\label{s:zero}
The following lemma bounds the order of vanishing of a linear form with polynomial coefficients in a solution of a system such as \eqref{eq:system}. It involves no bound on the size of the coefficients.

\begin{lemma}\label{l:zero}
Let $k$ be a field of characteristic zero, $\theta=w\,\dd/\dd w$, and let $d\in k[w]$ and $P\in M_N(k[w])$ have degrees at most $D$, with $d(0)\ne0$ and $P(0)$ nilpotent. Let $Y\in k[[w]]^N$ satisfy $d\,\theta Y=PY$, and let $\ell\in k[w]^N$ be a row with entries of degree at most $h$. If $\ell Y\ne0$, then
\begin{equation}\label{eq:zero}
\ord_{w=0}(\ell Y)\le Nh+D\,\frac{N(N-1)}{2} .
\end{equation}
\end{lemma}

\begin{proof}
For a row $v$ with entries in $K=k((w))$ put $\fD v=d\,\theta v+vP$. Then $\fD(fv)=d\,\theta(f)\,v+f\,\fD v$ for $f\in K$, and, since $PY=d\,\theta Y$,
\begin{equation}\label{eq:DvY}
(\fD v)\,Y=d\,(\theta v)\,Y+v\,PY=d\,(\theta v)\,Y+d\,v\,\theta Y=d\,\theta(vY) .
\end{equation}
Let $\ell_i=\fD^i\ell$. Since $\theta$ does not raise the degree of a polynomial and $d$, $P$ have degrees at most $D$, these are rows with polynomial entries of degree at most $h+iD$, and $\ell_iY=(d\theta)^i(\ell Y)$ by \eqref{eq:DvY}. Let $s\le N$ be the dimension over $k(w)$ of the space $W$ spanned by all $\ell_i$. Then $\ell_0,\dots,\ell_{s-1}$ are linearly independent: let $i$ be the smallest index with a dependence $\ell_i=\sum_{j<i}f_j\ell_j$, $f_j\in k(w)$, and let $W'$ be the span of $\ell_0,\dots,\ell_{i-1}$. Then
\[
\ell_{i+1}=\fD\ell_i=\sum_{j<i}\bigl(d\,\theta(f_j)\,\ell_j+f_j\,\ell_{j+1}\bigr)\in W',
\]
because $\ell_i\in W'$; more generally $\fD W'\subset W'$ by the same computation, so that all $\ell_m$ lie in $W'$. Hence $W=W'$ and $i=s$. In particular $W$ is stable under $\fD$.

Let $O=k[[w]]$ and $E=W_K\cap O^N$, where $W_K=W\otimes K$. The ring $O$ is a discrete valuation ring, and $E$ is a submodule of $O^N$; hence $E$ is free of finite rank. Its rank is $s$, because every element of $W_K$ becomes an element of $E$ after multiplication by a power of $w$, so that $E\otimes_OK=W_K$. The module $E$ is saturated in $O^N$, that is, $E\cap wO^N=wE$: if $wx\in W_K$ with $x\in O^N$, then $x\in W_K\cap O^N=E$. Finally $E$ is stable under $\fD$: the operator $\fD$ maps $O^N$ to itself because $d$ and $P$ are polynomials, and it maps $W_K$ to itself because $W$ is stable and $\fD(fv)=d\,\theta(f)v+f\,\fD v$ for $f\in K$.

By saturation the map $E/wE\to O^N/wO^N=k^N$ is injective. The operator $\fD$ maps $wO^N$ into itself, since $\fD(wv)=dw\,v+w\,\fD v$, and for $v\in O^N$ one has $\theta v\in wO^N$, so that $\fD v\equiv v(0)P(0)$ modulo $wO^N$. Thus $\fD$ induces on $O^N/wO^N=k^N$ the multiplication by $P(0)$ on the right, which is nilpotent; hence the endomorphism of the subspace $E/wE$ induced by $\fD$ is nilpotent.

Choose an $O$-basis of $E$ and let $S$ be the $s\times N$ matrix whose rows are the elements of this basis. Let $\Lambda$ be the matrix with rows $\ell_0,\dots,\ell_{s-1}$. These rows lie in $E$, so that $\Lambda=BS$ with $B\in M_s(O)$, and $\det B\ne0$ because the rows of $\Lambda$ are independent. Since $\Lambda$ has rank $s$, the determinant $\det\Lambda_I$ of the submatrix formed by some set $I$ of $s$ columns is not zero; it is a polynomial of degree at most
\[
q=\sum_{i=0}^{s-1}(h+iD)=sh+D\,\frac{s(s-1)}2 .
\]
A nonzero polynomial of degree at most $q$ vanishes at $w=0$ to order at most $q$. From $\det\Lambda_I=\det B\cdot\det S_I$ and $\det S_I\in O$ one gets $\ord\det B\le\ord\det\Lambda_I\le q$, and the formula for the inverse by cofactors shows that the entries of $B^{-1}$ have poles of order at most $q$.

Suppose now that $R=\ell Y$ is not zero and that $\ord R>q$. The entries of $\Lambda Y$ are $\ell_iY=(d\theta)^iR$, and they have order greater than $q$, because neither $\theta$ nor the multiplication by $d$ lowers the order of a power series. Hence $\zeta:=SY=B^{-1}\Lambda Y$ lies in $wO^s$, and $\zeta\ne0$ because $B\zeta=\Lambda Y$ has the entry $R$. As $E$ is stable under $\fD$, there is a matrix $C\in M_s(O)$ with $\fD S=CS$ (the operator applied to each row), and $C(0)$ is nilpotent, because it is the matrix, in the basis of $E/wE$ given by the rows of $S$, of the endomorphism induced by $\fD$. By \eqref{eq:DvY}, $d\,\theta\zeta=(\fD S)Y=C\zeta$. Write $\zeta=w^m\zeta_0+O(w^{m+1})$ with $m\ge1$ and $\zeta_0\in k^s$, $\zeta_0\ne0$. Comparing the coefficients of $w^m$ gives $d(0)\,m\,\zeta_0=C(0)\zeta_0$, so that $d(0)m\ne0$ is an eigenvalue of the nilpotent matrix $C(0)$. This contradiction shows $\ord R\le q$, and $q\le Nh+DN(N-1)/2$ because $s\le N$.
\end{proof}

In particular, if the Taylor coefficients of $\ell Y$ of all indices from $0$ to $Nh+DN(N-1)/2$ vanish, then $\ell Y=0$.

\section{The two identities}\label{s:ident}
The two statements of Theorem~\ref{t:A} are now written as linear relations for the solution $Y$ of \eqref{eq:system} and proved as identities between power series.

\subsection{The series \texorpdfstring{$\Zm$}{Z30}}\label{ss:Z}
Write $G=\sum_jg_jX^j$ and $H=\sum_jh_jX^j$. For a number $s$,
\begin{equation}\label{eq:LZs}
L_Z\,X^s=\sum_{j=0}^{4}\bigl(s+\tfrac j2\bigr)\bigl(s(s+j)\,g_j-h_j\bigr)X^{s+j},
\end{equation}
because the four terms of \eqref{eq:LZ} contribute $g_js^3$, $\frac32jg_js^2$, $(\frac12j^2g_j-h_j)s$ and $-\frac12jh_j$ to the coefficient of $X^{s+j}$, and $s^3+\frac32js^2+\frac12j^2s=s(s+\frac j2)(s+j)$. The term $j=0$ is $s^3X^s$. Hence a power series $\sum_nT(n)X^n$ is annihilated by $L_Z$ if and only if
\begin{equation}\label{eq:Trec}
m^3\,T(m)=\sum_{j=1}^{4}\bigl(m-\tfrac j2\bigr)\bigl(h_j-m(m-j)\,g_j\bigr)T(m-j)\qquad(m\ge1),
\end{equation}
which is the recurrence \cite[(2.8)]{CCY}; the solution with $T(0)=1$ is unique and begins with $1,-2,8,-24,100,-352$. The singular points of $L_Z$ are $0$, $\infty$ and the zeros $-1$, $-\frac14$, $-\frac15$, $\frac14$ of $G$, so that, by the existence theorem for linear differential equations in the complex domain \cite{Ince}, $\Zm$ converges for $|X|<\frac15$, the distance from $0$ to the nearest other singular point, and has an analytic continuation along every path that starts at $0$ and avoids these points otherwise.

\subsection{Two rows}\label{ss:rows}
Let $X=w/(1-5w)$. Then $\dd X/\dd w=(1-5w)^{-2}$, so that $\theta_X=X\,\frac{\dd}{\dd X}=\frac w{1-5w}\,(1-5w)^2\frac{\dd}{\dd w}=(1-5w)\,\theta$. Let
\[
q_\rho=\frac{\theta\rho}{\rho}=-\frac{4w}{1-4w}-\frac{w}{2(1-w)}+\frac{15w}{2(1-5w)} .
\]
With the matrix $M$ of \eqref{eq:M} define rows of length $18$ by
\begin{equation}\label{eq:Cj}
C_0=e_1,\qquad C_{j+1}=(1-5w)\bigl(\theta C_j+C_jM-q_\rho C_j\bigr)\quad(j=0,1,2).
\end{equation}
Since $\theta Y=MY$, one has $\theta(C\,Y)=(\theta C+CM)Y$ for every row $C$, and $\theta(\rho^{-1})=-q_\rho\,\rho^{-1}$. Hence
\[
\theta_X\bigl(\rho^{-1}C_jY\bigr)=(1-5w)\,\rho^{-1}\bigl(-q_\rho C_j+\theta C_j+C_jM\bigr)Y=\rho^{-1}C_{j+1}Y,
\]
and therefore, since $C_0Y=F$,
\begin{equation}\label{eq:thX}
\theta_X^{\,j}\Bigl(\frac F\rho\Bigr)=\frac{C_jY}{\rho}\qquad(0\le j\le3).
\end{equation}
Write $L_Z=\sum_{j=0}^3\lambda_j(X)\theta_X^j$ and put
\begin{align}
\ell^{(1)}&=(w-1)^2(4w-1)^2(5w-1)^3\sum_{j=0}^{3}\lambda_j\Bigl(\frac{w}{1-5w}\Bigr)C_j,\label{eq:l1}\\
\ell^{(2)}&=15(w-1)(3w-1)(w^2-6w+1)\,e_7+w(21w^3-53w^2+53w-9)\,e_1\notag\\
&\qquad-2(w-1)(4w-1)(21w^2-20w+3)\,e_1M .\label{eq:l2}
\end{align}
By \eqref{eq:thX}, $\ell^{(1)}Y$ is $(w-1)^2(4w-1)^2(5w-1)^3\rho$ times $L_Z(F/\rho)$, and since $e_1MY=\theta F$ and $e_7Y=J$, the equation $\ell^{(2)}Y=0$ is \eqref{eq:A2}.

\begin{proposition}\label{p:resid}
The rows $\ell^{(1)}$ and $\ell^{(2)}$ have polynomial entries, of degrees at most $9$ and $4$, respectively, and
\[
\ell^{(1)}Y=0,\qquad\ell^{(2)}Y=0 .
\]
\end{proposition}

\begin{proof}
The rows are given by the explicit formulas \eqref{eq:Cj}, \eqref{eq:l1} and \eqref{eq:l2}; they are computed in exact arithmetic, and their entries are polynomials of the stated degrees (Section~\ref{s:code}). Write $P=\sum_{j=0}^{10}P_jw^j$, $d=\sum_{j=0}^{9}d_jw^j$ and $Y=\sum_{n\ge0}y_nw^n$. Comparing coefficients in \eqref{eq:system} gives
\begin{equation}\label{eq:yrec}
(d_0n-P_0)\,y_n=\sum_{j=1}^{\min(n,10)}\bigl(P_j-d_j(n-j)\bigr)y_{n-j}\qquad(n\ge1),
\end{equation}
and since $P_0^3=0$ and $d_0=-2$,
\[
(d_0n-P_0)^{-1}=\frac1{d_0n}+\frac{P_0}{(d_0n)^2}+\frac{P_0^2}{(d_0n)^3} .
\]
Starting from $y_0=(1,0,\dots,0)$, the vectors $y_n$ are computed in exact arithmetic for $0\le n\le2160$; they have integer entries. The coefficients of $w^n$ in $\ell^{(1)}Y$ and in $\ell^{(2)}Y$ are finite sums of entries of $y_{n-9},\dots,y_n$ with integer coefficients, and they are found to be zero for all $n$ with $0\le n\le2160$. By Lemma~\ref{l:zero} with $N=18$ and $D=10$, a nonzero $\ell^{(1)}Y$ would have order at most $18\cdot9+10\cdot153=1692$ and a nonzero $\ell^{(2)}Y$ order at most $18\cdot4+1530=1602$. Both numbers are smaller than $2160$, so that both series vanish.
\end{proof}

As a control of the system \eqref{eq:system} itself, the coefficients of $F$ and $J$ up to $w^{40}$ were also computed directly from \eqref{eq:FJ}; they agree with the first and seventh entries of $y_n$. One finds
\[
F=1+w+7w^2+47w^3+323w^4+2279w^5+\cdots,\quad J=w+8w^2+65w^3+536w^4+4459w^5+\cdots .
\]

\begin{proof}[Proof of Theorem~\ref{t:A} for power series]
By Proposition~\ref{p:resid} and \eqref{eq:thX}, $L_Z(F/\rho)=0$ as a power series in $w$. The substitution $X=w/(1-5w)$ is an invertible change of the variable of formal power series, and $F/\rho=1+O(w)$; by the uniqueness of the solution of \eqref{eq:Trec} with $T(0)=1$ this gives $F/\rho=\Zm(X)$, which is \eqref{eq:A1}. Identity \eqref{eq:A2} is $\ell^{(2)}Y=0$.
\end{proof}

\section{Convergence on a segment}\label{s:conv}
The second part of Theorem~\ref{t:A} and the two other theorems need the functions at real points. Let $\mathcal I=[-1,\frac1{10}]$.

\begin{lemma}\label{l:conv}
There are an open neighbourhood $U$ of $\mathcal I$ in the complex plane and numbers $C>0$, $\vartheta<1$ such that all entries of $v_n(w)$ are bounded in absolute value by $C\vartheta^n$ for $w\in U$ and $n\ge0$. Consequently all moments $Y_k$ are analytic on $U$, the relations $\theta Y_k=L_0Y_k+L_1Y_{k+1}$ and \eqref{eq:system} hold on $U$, and so do $\ell^{(1)}Y=0$ and $\ell^{(2)}Y=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{l:T}(i), $|T_n(b,c)|\le\mu(b,c)^n$ for all complex $b$ and $c$, and the function $\mu$ is continuous. Let $\mu_A(w)=\mu(1-3w,w^2)$, $\mu_B(w)=\mu(1,w)$ and $\varkappa(w)=|r(w)|\,\mu_A(w)\,\mu_B(w)^2$. For $w=-x$ with $0\le x\le1$ the two maxima are those of $|1+3x+2x\cos s|$ and of $|1+2\mathrm{i}\sqrt x\cos s|$, so that $\mu_A=1+5x$, $\mu_B=\sqrt{1+4x}$ and
\[
\varkappa=\frac{x(1+5x)}{(1+x)(1+4x)}<1,\qquad\text{since }(1+x)(1+4x)-x(1+5x)=1+4x-x^2>0 .
\]
For $0\le w\le\frac1{10}$ the two maxima are those of $|1-3w+2w\cos s|$ and of $|1+2\sqrt w\cos s|$, so that $\mu_A=1-w$, $\mu_B=1+2\sqrt w$ and
\[
\varkappa=\frac{w\,(1+2\sqrt w)^2}{(1-4w)^2}=\frac{w}{(1-2\sqrt w)^2}<1,\qquad\text{since }\sqrt w<\tfrac13 .
\]
Thus $\varkappa<1$ on the compact set $\mathcal I$, and by continuity $\varkappa\le\vartheta<1$ on a neighbourhood $U$ of $\mathcal I$, on which moreover $\mu_A$ and $\mu_B$ are bounded from below by a positive constant, because $\mu_A\ge|1-w|$ and $\mu_B\ge1$. The entries of $v_n$ are the products $r^nA_{n-a}B_{n-b}B_{n-c}$ with $a,b,c\in\{0,1\}$, and they are bounded by $\mu_A^{-a}\mu_B^{-b-c}\varkappa^n\le C\vartheta^n$.

Hence the series $\sum_nn^kv_n$ converge uniformly on $U$, and their sums are analytic. The identities \eqref{eq:termwise} are identities between rational functions without poles on $\mathcal I$, since $d_A$ and $d_B$ are positive there; after shrinking $U$ they may be summed termwise. The matrix $I_6-rR_3$ is invertible on $\mathcal I$ by \eqref{eq:det}, whose zeros are $\frac13$, $\frac15$, $\frac19$ and $3\pm2\sqrt2$, and $d$ has no zero on $\mathcal I$. This gives \eqref{eq:system} on $U$. Finally the analytic functions $\ell^{(i)}Y$ on the connected set $U$ have vanishing Taylor series at $0$ by Proposition~\ref{p:resid}, so that they vanish identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:A}, completed]
The convergence and \eqref{eq:A2} on $\mathcal I$ are contained in Lemma~\ref{l:conv}; note that the function $J$ of \eqref{eq:FJ} is the first entry of $Y_1$. On $\mathcal I$ the numbers $1-4w$, $1-w$ and $1-5w$ are positive, so that $\rho$ is analytic and positive there, and $w\mapsto X=w/(1-5w)$ maps $\mathcal I$ increasingly onto $[-\frac16,\frac15]$. This segment contains no zero of $G$; hence $\Zm$ has an analytic continuation along it (Section~\ref{ss:Z}), and $F/\rho$ and $\Zm(w/(1-5w))$ are analytic in a neighbourhood of $\mathcal I$. They coincide near $w=0$, hence on $\mathcal I$.
\end{proof}

\section{The companions}\label{s:comp}
The weights of degree five are handled through the moments of orders three, four and five.

\begin{lemma}\label{l:higher}
For $k\ge0$,
\begin{equation}\label{eq:higher}
(I_6-rR_3)\,Y_{k+3}=r\sum_{(a,j)\ne(k,3)}\binom ka\,R_j\,Y_{a+j},
\end{equation}
where the sum is over $0\le a\le k$ and $0\le j\le3$. Consequently there are rows $\mu_k$ of length $18$ with entries in $\Q(w)$, without poles on $\mathcal I$, such that
\begin{equation}\label{eq:mu}
\sum_{n=0}^{\infty}n^k\,r^nA_nB_n^2=\mu_kY\qquad(k\ge0);
\end{equation}
here $\mu_0=e_1$, $\mu_1=e_7$, $\mu_2=e_{13}$.
\end{lemma}

\begin{proof}
Multiply the second identity of \eqref{eq:termwise} by $(n+1)^k=\sum_a\binom kan^a$ and sum over $n\ge0$. The left side becomes $\sum_{n\ge0}(n+1)^{k+3}v_{n+1}=Y_{k+3}$ and the right side $r\sum_{a,j}\binom kaR_jY_{a+j}$; the term with $(a,j)=(k,3)$ is $rR_3Y_{k+3}$. Let $E_0,E_1,E_2$ be the matrices of size $6\times18$ with $Y_k=E_kY$ for $k\le2$; they consist of a unit matrix $I_6$ in the columns $6k+1,\dots,6k+6$ and zeros elsewhere. For $k\ge0$ define
\begin{equation}\label{eq:Ek}
E_{k+3}=r\,(I_6-rR_3)^{-1}\sum_{(a,j)\ne(k,3)}\binom ka\,R_j\,E_{a+j} .
\end{equation}
The indices $a+j$ on the right are smaller than $k+3$, so that \eqref{eq:Ek} defines the matrices recursively, and \eqref{eq:higher} gives $Y_k=E_kY$ for all $k$ by induction. The entries of $E_k$ are rational functions whose denominators divide a power of the denominators of $r$, $R_j$ and of the determinant \eqref{eq:det}, which have no zero on $\mathcal I$. The row $\mu_k$ is the first row of $E_k$. On $\mathcal I$ these are relations between analytic functions by Lemma~\ref{l:conv}.
\end{proof}

With the operator $\fD v=d\,\theta v+vP$ of the proof of Lemma~\ref{l:zero} put
\[
N_1=\ell^{(1)},\quad N_2=\fD\ell^{(1)},\quad N_3=\fD^2\ell^{(1)},\quad N_4=\ell^{(2)},\quad N_5=\fD\ell^{(2)},\quad N_6=\fD^2\ell^{(2)} .
\]
These rows have polynomial entries, and $N_iY=0$ on $U$ by \eqref{eq:DvY} and Lemma~\ref{l:conv}.

\begin{proposition}\label{p:null}
Let $w_1=-1$, $w_2=\frac1{10}$, $w_3=-\frac15$, $w_4=-\frac1{11}$, and write $V_j(n)=A_j+B_jn$ for the weights of Theorem~\ref{t:B}. At $w=w_j$ the six rows $N_1,\dots,N_6$ are linearly independent, and the vectors $(q_0,q_1,q_2,\lambda)\in\Q^4$ for which
\begin{equation}\label{eq:rowrel}
q_0\mu_3+q_1\mu_4+q_2\mu_5-\lambda\,(A_j\mu_0+B_j\mu_1)\quad\text{lies in the span of }N_1(w_j),\dots,N_6(w_j)
\end{equation}
form a space of dimension one. It is spanned by the vector with $q_2n^2+q_1n+q_0=Q_j(n)$ and $\lambda=\lambda_j$, in the notation of Theorem~\ref{t:B}.
\end{proposition}

\begin{proof}
The rows $\mu_3,\mu_4,\mu_5$ are the first rows of the matrices $E_3,E_4,E_5$ of \eqref{eq:Ek}, evaluated at $w=w_j$, and the rows $N_i$ are given by their definition. Let $\mathcal M_j$ be the matrix of size $10\times18$ with rational entries whose rows are
\[
\mu_3(w_j),\quad\mu_4(w_j),\quad\mu_5(w_j),\quad A_j\mu_0+B_j\mu_1,\quad N_1(w_j),\ \dots,\ N_6(w_j) .
\]
The statement is equivalent to the following two facts: the last six rows of $\mathcal M_j$ have rank six, and the space of rows $x\in\Q^{10}$ with $x\,\mathcal M_j=0$ has dimension one and is spanned by a vector whose first four entries are $(q_0,q_1,q_2,-\lambda_j)$ with $q_2n^2+q_1n+q_0=Q_j(n)$. Both facts are established by Gaussian elimination over $\Q$, carried out in exact arithmetic for each of the four matrices by the program of Section~\ref{s:code}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:B}]
Apply the row \eqref{eq:rowrel} to the vector $Y(w_j)$. By $N_i(w_j)Y(w_j)=0$ and \eqref{eq:mu},
\[
\sum_{n=0}^{\infty}n^3(q_2n^2+q_1n+q_0)\,r^nA_nB_n^2=\lambda\sum_{n=0}^{\infty}(A_j+B_jn)\,r^nA_nB_n^2\qquad\text{at }w=w_j,
\]
and by \eqref{eq:homog} with $t=1/w_j=-1,10,-5,-11$ the summands are $n^3Q_j(n)\,a_{j,n}$ and $V_j(n)\,a_{j,n}$, for the vector of Proposition~\ref{p:null}. This is \eqref{eq:B}. The convergence is absolute by Lemma~\ref{l:conv}.
\end{proof}

\section{The evaluations}\label{s:eval}
In this section the values of \cite{CCY} are transported to the trinomial series.

\subsection{The modular input}\label{ss:input}
The following statements are \cite[Theorem~2.4, parts (5) and (6)]{CCY} for $\ell=30$, with the entries of \cite[Table~39]{CCY} in which the Hauptmodul is rational, and \cite[Example~6.3]{CCY}.

\begin{theorem}[Campbell, Cooper and Ye]\label{t:CCY}
Let $(X_0,N,\lambda,L)$ be one of
\begin{gather*}
\bigl(-\tfrac16,3,0,60\bigr),\quad\bigl(-\tfrac1{10},7,\tfrac4{21},60\bigr),\quad\bigl(-\tfrac1{16},11,\tfrac5{22},60\bigr),\quad\bigl(-\tfrac1{50},23,\tfrac{316}{1449},60\bigr),\\
\bigl(\tfrac1{20},7,\tfrac{11}{28},30\bigr),\quad\bigl(\tfrac1{44},11,\tfrac{25}{84},30\bigr),\quad\bigl(\tfrac15,2,\tfrac23,30\bigr).
\end{gather*}
Then
\begin{equation}\label{eq:CCY}
\sum_{n=0}^{\infty}T(n)\,(n+\lambda)\,X_0^{\,n}=\frac1{2\pi}\sqrt{\frac{L}{N\,G(X_0)}} ,
\end{equation}
where the series converges absolutely in the first six cases and conditionally in the last one.
\end{theorem}

In the first four cases $X_0=X_{30}(-e^{-2\pi\sqrt{N/60}})$, in the last three $X_0=X_{30}(e^{-2\pi\sqrt{N/30}})$. The right side of \eqref{eq:CCY} is $\frac{25}{12\pi}$ in the last case.

\begin{corollary}\label{c:values}
For the seven quadruples of Theorem~\ref{t:CCY},
\[
\bigl[(\theta_X+\lambda)\Zm\bigr](X_0)=\frac1{2\pi}\sqrt{\frac{L}{N\,G(X_0)}},
\]
where for $X_0=\frac15$ the left side is the value of the analytic continuation along $[0,\frac15]$.
\end{corollary}

\begin{proof}
For $|X_0|<\frac15$ the left side of \eqref{eq:CCY} is the Taylor series of $(\theta_X+\lambda)\Zm$. For $X_0=\frac15$ the function $(\theta_X+\frac23)\Zm$ is analytic in a neighbourhood of the segment $[0,\frac15]$ (Section~\ref{ss:Z}), its Taylor series at $0$ converges at $X=\frac15$ by Theorem~\ref{t:CCY}, and by Abel's limit theorem the sum of the series is the limit of the function as $X\to\frac15$ from the left, that is, the value of the continuation.
\end{proof}

\subsection{Transfer of a linear weight}\label{ss:transfer}
Let
\begin{equation}\label{eq:alphabeta}
\alpha=-\frac{w(21w^3-53w^2+53w-9)}{15(w-1)(3w-1)(w^2-6w+1)},\qquad\beta=\frac{2(4w-1)(21w^2-20w+3)}{15(3w-1)(w^2-6w+1)},
\end{equation}
so that \eqref{eq:A2} reads $J=\alpha F+\beta\,\theta F$ on $\mathcal I$; the denominators have no zero on $\mathcal I$.

\begin{lemma}\label{l:transfer}
Let $w\in\mathcal I$ with $\beta(w)\ne0$, let $A$ and $B\ne0$ be numbers and $X=w/(1-5w)$. Then
\begin{equation}\label{eq:transfer}
\begin{gathered}
\sum_{n=0}^{\infty}(A+Bn)\,r^nA_nB_n^2=\mathcal C\,\bigl[(\theta_X+\lambda)\Zm\bigr](X),\\
\mathcal C=\frac{\rho\,B\,\beta}{1-5w},\qquad\lambda=\frac{(1-5w)(A+B\alpha+B\beta q_\rho)}{B\beta} .
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
By Theorem~\ref{t:A}, $F=\rho\,\Zm(X)$ and $\theta F=\rho\bigl(q_\rho\Zm+(1-5w)^{-1}\theta_X\Zm\bigr)$, because $\theta=(1-5w)^{-1}\theta_X$. Hence $AF+BJ=(A+B\alpha)F+B\beta\,\theta F=\rho\bigl((A+B\alpha+B\beta q_\rho)\Zm+B\beta(1-5w)^{-1}\theta_X\Zm\bigr)$.
\end{proof}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.6}
\caption{The seven points: $t=1/w$, the value $X_0=w/(1-5w)$, the data $(N,L,\lambda)$ of Theorem~\ref{t:CCY}, the constant $\mathcal C$ of Lemma~\ref{l:transfer} for the weight of the series, and $\frac12\sqrt{L/(NG(X_0))}$.}\label{tab:transfer}
\begin{tabular}{@{}l r c c c c c c c@{}}\toprule
series & $t$ & $w$ & $X_0$ & $N$ & $L$ & $\lambda$ & $\mathcal C$ & $\frac12\sqrt{\frac{L}{NG(X_0)}}$\\\midrule
\eqref{eq:VIII1} & $-1$ & $-1$ & $-\frac{1}{6}$ & $3$ & $60$ & $0$ & $\frac{275\sqrt{3}}{162}$ & $\frac{18\sqrt{5}}{5}$\\
\eqref{eq:VIII2} & $10$ & $\frac{1}{10}$ & $\frac{1}{5}$ & $2$ & $30$ & $\frac{2}{3}$ & $\frac{17424\sqrt{5}}{25}$ & $\frac{25}{12}$\\
\eqref{eq:VIII3} & $-5$ & $-\frac{1}{5}$ & $-\frac{1}{10}$ & $7$ & $60$ & $\frac{4}{21}$ & $\frac{3969\sqrt{15}}{100}$ & $\frac{50}{21}$\\
\eqref{eq:VIII4} & $-11$ & $-\frac{1}{11}$ & $-\frac{1}{16}$ & $11$ & $60$ & $\frac{5}{22}$ & $\frac{373725\sqrt{3}}{64}$ & $\frac{64\sqrt{15}}{165}$\\
\eqref{eq:C1} & $25$ & $\frac{1}{25}$ & $\frac{1}{20}$ & $7$ & $30$ & $\frac{11}{28}$ & $\frac{21987\sqrt{30}}{5}$ & $\frac{5\sqrt{15}}{21}$\\
\eqref{eq:C2} & $49$ & $\frac{1}{49}$ & $\frac{1}{44}$ & $11$ & $30$ & $\frac{25}{84}$ & $\frac{309780450\sqrt{33}}{121}$ & $\frac{11\sqrt{55}}{105}$\\
\eqref{eq:C3} & $-45$ & $-\frac{1}{45}$ & $-\frac{1}{50}$ & $23$ & $60$ & $\frac{316}{1449}$ & $\frac{289755081\sqrt{23}}{25000}$ & $\frac{1250}{1449}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{t:C}]
For each of the seven series let $t$ be as in Table~\ref{tab:transfer} and $w=1/t\in\mathcal I$. By \eqref{eq:homog} and $T_n(-b,c)=(-1)^nT_n(b,c)$ the series is $\sum_n(A+Bn)r^nA_nB_n^2$ at this point; for instance, for $t=-45$ one has $T_n(t-3,1)T_n(t,t)^2/(t(t-1)(t-4)^2)^n=(-1)^nT_n(48,1)T_n(45,-45)^2/4970070^n$. The values of $\alpha$, $\beta$, $q_\rho$ and $\rho$ at the seven points, and of $\Sigma=A+B\alpha+B\beta q_\rho$ for the weight $A+Bn$ of the series, are
\begin{center}\small
\renewcommand{\arraystretch}{1.5}
\begin{tabular}{@{}l c c c c c c c@{}}\toprule
series & $w$ & $\alpha$ & $\beta$ & $q_\rho$ & $\rho$ & weight & $\Sigma$\\\midrule
\eqref{eq:VIII1} & $-1$ & $- \tfrac{17}{120}$ & $\tfrac{11}{12}$ & $- \tfrac{1}{5}$ & $\tfrac{5 \sqrt{3}}{18}$ & $13+40\,n$ & $0$\\
\eqref{eq:VIII2} & $\tfrac{1}{10}$ & $\tfrac{1403}{12915}$ & $\tfrac{484}{1435}$ & $\tfrac{7}{9}$ & $\tfrac{18 \sqrt{5}}{25}$ & $113+1435\,n$ & $\tfrac{1936}{3}$\\
\eqref{eq:VIII3} & $- \tfrac{1}{5}$ & $- \tfrac{19}{280}$ & $\tfrac{21}{40}$ & $- \tfrac{2}{9}$ & $\tfrac{9 \sqrt{15}}{50}$ & $197+840\,n$ & $42$\\
\eqref{eq:VIII4} & $- \tfrac{1}{11}$ & $- \tfrac{1583}{39480}$ & $\tfrac{151}{329}$ & $- \tfrac{77}{480}$ & $\tfrac{15 \sqrt{3}}{32}$ & $7321+39480\,n$ & $\tfrac{11325}{4}$\\
\eqref{eq:C1} & $\tfrac{1}{25}$ & $\tfrac{9067}{314160}$ & $\tfrac{349}{935}$ & $\tfrac{55}{336}$ & $\tfrac{21 \sqrt{30}}{100}$ & $4189+44880\,n$ & $\tfrac{57585}{7}$\\
\eqref{eq:C2} & $\tfrac{1}{49}$ & $\tfrac{25949}{1939360}$ & $\tfrac{4683}{12121}$ & $\tfrac{1127}{15840}$ & $\tfrac{45 \sqrt{33}}{242}$ & $2789843+31999440\,n$ & $4097625$\\
\eqref{eq:C3} & $- \tfrac{1}{45}$ & $- \tfrac{4843}{396060}$ & $\tfrac{4081}{9840}$ & $- \tfrac{324}{5635}$ & $\tfrac{49 \sqrt{23}}{250}$ & $18611+158424\,n$ & $\tfrac{322399}{25}$\\
\bottomrule
\end{tabular}
\end{center}
For instance, at $w=-1$ the definitions \eqref{eq:alphabeta} give $\alpha=\frac{-136}{15\cdot(-2)(-4)\cdot8}=-\frac{17}{120}$ and $\beta=\frac{2\cdot(-5)\cdot44}{15\cdot(-4)\cdot8}=\frac{11}{12}$, moreover $q_\rho=\frac45+\frac14-\frac54=-\frac15$ and $\rho=5\sqrt2/6^{3/2}=\frac5{18}\sqrt3$, so that $\Sigma=13-\frac{17}3-\frac{22}3=0$ and $\mathcal C=\frac5{18}\sqrt3\cdot40\cdot\frac{11}{12}\cdot\frac16=\frac{275}{162}\sqrt3$. In every row, \eqref{eq:transfer} gives $\lambda=(1-5w)\Sigma/(B\beta)$ and $\mathcal C=\rho B\beta/(1-5w)$, which are the numbers of Table~\ref{tab:transfer}; the number $\lambda$ is the one of Theorem~\ref{t:CCY} for $X_0=w/(1-5w)$, and $\beta(w)\ne0$. By Lemma~\ref{l:transfer} and Corollary~\ref{c:values} the sum is $\mathcal C$ times the last column of the table, divided by $\pi$; the seven products are $\frac{55}9\sqrt{15}$, $1452\sqrt5$, $\frac{189}2\sqrt{15}$, $6795\sqrt5$, $15705\sqrt2$, $2950290\sqrt{15}$ and $\frac{199969}{20}\sqrt{23}$. This proves \eqref{eq:VIII1}--\eqref{eq:C3}, and \eqref{eq:VIIIS} follows from Theorem~\ref{t:B}: the four constants are the products of $\lambda_1,\dots,\lambda_4$ with $\frac{55}9$, $1452$, $\frac{189}2$ and $6795$.
\end{proof}

\begin{remark}[Reconstruction of the weights]\label{r:reconstruct}
Formula \eqref{eq:transfer} can be read backwards. For a value $X_0$ of the Hauptmodul and the corresponding $\lambda$ put $w=X_0/(1+5X_0)$. If $w\in\mathcal I$ and $\beta(w)\ne0$, the weight $A+Bn$ with
\[
\frac AB=\frac{\beta\,\lambda}{1-5w}-\alpha-\beta\,q_\rho
\]
gives a series that is evaluated by \eqref{eq:CCY}. For rational $X_0$ and $\lambda$ the ratio is rational. The table \cite[Table~39]{CCY} has exactly seven rows with rational $X_0$, apart from the two singular points $X_0=\frac14$ and $X_0=-\frac15$; they are the seven rows of Table~\ref{tab:transfer}, and the weights of Theorem~\ref{t:C} are the primitive integral solutions of the displayed equation. In this sense the four series of Sun and the three series \eqref{eq:C1}--\eqref{eq:C3} are all the series of this family that the rational part of the table of level $30$ produces.
\end{remark}

\section{Remarks}\label{s:remarks}
The remarks of this section are not used in the proofs of the theorems.

\begin{remark}[A weight with vanishing sum]\label{r:null}
The linear algebra of Proposition~\ref{p:null} also produces weights whose series vanish. At the first point the row $\sum_{i=0}^4z_i\mu_i(-1)$ with
\begin{multline*}
z_4n^4+z_3n^3+z_2n^2+z_1n+z_0=5630759509368102912\,n^4-7124985135931286016\,n^3\\
+5537332128005426880\,n^2+2489708234695967032\,n\\
+464883349989018919
\end{multline*}
lies in the span of $N_1(-1),\dots,N_6(-1)$, so that $\sum_{n\ge0}(z_4n^4+\cdots+z_0)\,a_{1,n}=0$.
\end{remark}

\begin{remark}[The point on the circle of convergence]\label{r:boundary}
For (VIII2) the value $X_0=\frac15$ lies on the circle of convergence of $\Zm$, whose nearest singular point is $-\frac15$, although the trinomial series converges geometrically: the terms of \eqref{eq:VIII2} decrease like $(9(10+2\sqrt{10})^2/3240)^n$, and $9(10+2\sqrt{10})^2/3240<\frac34$. The factor $\rho$ and the change of variable $X=w/(1-5w)$ move the singular point $X=-\frac15$ to $w=\infty$. On the modular side the point is $q=e^{-2\pi\sqrt{2/30}}$; the program of Section~\ref{s:code} confirms numerically, from the eta quotients, that $X_{30}$ takes the seven values of Theorem~\ref{t:CCY} at the seven points $q$ and that the modular form satisfies the seven equations of Corollary~\ref{c:values}.
\end{remark}

\begin{remark}[Other rows]\label{r:other}
The rows of \cite[Table~39]{CCY} with quadratic irrational $X_0$ give, by Lemma~\ref{l:transfer}, series of the same shape with parameters and weights in real quadratic fields, whenever $w=X_0/(1+5X_0)$ lies in $\mathcal I$. They are not written out here.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{08\_Type\_VIII}. The program requires Python~3 with SymPy and mpmath. It ends with the line \texttt{ALL CHECKS PASSED}, and a failed check stops it with the name of the statement.

\smallskip\noindent
\emph{The program} \texttt{verify\_viii.py} (about one minute). Block~1 sums the eleven series of Theorem~\ref{t:C} numerically and compares them with their constants to forty digits. Block~2 builds the matrices of Lemma~\ref{l:vn} and Proposition~\ref{p:system}, verifies the properties of $P$ and $d$ and formula \eqref{eq:det}, and checks the two identities \eqref{eq:termwise} for $n\le4$ with explicit polynomials. Block~3 computes the vectors $y_n$ for $n\le2160$ from \eqref{eq:yrec}, compares the first $41$ coefficients of $F$ and $J$ with a direct expansion of \eqref{eq:FJ}, builds the rows \eqref{eq:l1} and \eqref{eq:l2} and verifies Proposition~\ref{p:resid}. Block~4 verifies \eqref{eq:LZs}, the integrality of $T(n)$ for $n\le60$, the identity $\Zm(X_{30})^2X_{30}^3=\eta_1\eta_2\eta_3\eta_5\eta_6\eta_{10}\eta_{15}\eta_{30}$ between $q$-series up to $q^{36}$, identity \eqref{eq:A1} up to $w^{40}$ from the numbers $T(n)$, and the numerical statements of Remark~\ref{r:boundary}. Block~5 verifies Table~\ref{tab:transfer}, the seven products in the proof of Theorem~\ref{t:C} and Remark~\ref{r:reconstruct} in exact arithmetic. Block~6 verifies Proposition~\ref{p:null}, the four constants \eqref{eq:VIIIS} and Remark~\ref{r:null}.

\smallskip\noindent
The statements proved by computation are the following: the properties of $P$ and formula \eqref{eq:det} in Proposition~\ref{p:system}; the degrees of the rows and the vanishing of $2161$ Taylor coefficients in Proposition~\ref{p:resid}; Proposition~\ref{p:null}; the entries of Table~\ref{tab:transfer}; and Remark~\ref{r:null}. Everything else is proved in the text or quoted from \cite{CCY}.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the parametrisation of level $30$, the differential system of rank eighteen, the zero estimate, the two rows, the transfer of the linear weights, the three further series and the relations of the companions through the six null rows. The audit carried out by S.P.M. added an independent verification program, the lemma on convergence on the segment, the separation of the statements that do not depend on \cite{CCY}, and the remark on the reconstruction of the weights.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} The system, the $2161$ Taylor coefficients of the two rows, the transfers and the relations of the companions were verified in exact arithmetic by the program \texttt{verify\_viii.py}, written during the audit independently of V.M.'s computations; every series was compared numerically with its closed form. The authors are responsible for the content.

\end{document}